\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,urlcolor=blue!50!black,citecolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={Sharp constants in the one-dimensional martingale Wasserstein inequality},pdfauthor={Peiwei Wu and Qian Peng}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\cost}{\mathcal M}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\title{Sharp constants in the one-dimensional\\ martingale Wasserstein inequality}
\author{Peiwei Wu\qquad Qian Peng\thanks{Corresponding author.}}
\date{1 December 2026}
\begin{document}\maketitle
\begin{abstract}
Jourdain and Margheriti's one-dimensional martingale Wasserstein inequality compares the least martingale transport cost with the ordinary Wasserstein distance and a centered moment of the terminal law. We determine its optimal constant for the remaining exponents $1<p<2$. It is $1+A_p$, where $A_p$ is the maximum of $(1-t)(t^{p-1}+(1-t)^{p-1})$ on $[0,1]$. In particular, the constant tends to three as $p$ decreases to one, although its value at one is two. An ordered pairing of quantiles reduces the problem to transport between two-point laws. The sharp value is approached when one endpoint becomes rare, and every fixed pair of distinct laws satisfies a strict inequality. Replacing the Wasserstein distance by the uniform quantile distance yields a second sharp constant, $2A_p$, for which a symmetric pair attains equality.
\end{abstract}
\noindent\small\textbf{Keywords}\quad Martingale optimal transport, convex order, Wasserstein distance, sharp constants.\par\normalsize

\section{The missing range of exponents}
How much does the martingale constraint increase the transport cost between two prescribed laws on the real line? Ordinary optimal transport can match their quantiles in increasing order. A martingale must also preserve the mean at each starting point. For example, if the terminal law is supported on zero and one, a starting point $x$ between these endpoints must send mass to one with probability $x$. Once the starting law is given, this constraint fixes the coupling completely.

Jourdain and Margheriti~\cite{JM} bound the least martingale cost by a product involving the ordinary Wasserstein distance and the spread of the terminal law. Their Proposition~1 determines the optimal constant at $p=1$ and for $p\ge2$. For $1<p<2$ it gives different upper and lower bounds. The two-point example above will suffice to close that gap once the probabilities of its endpoints are allowed to vary independently of the transport scale.

Let $\mu,\nu$ be probability measures on $\R$ with finite $p$th moments, ordered by $\mu\le_{\rm cx}\nu$. This means that $\int\phi\,d\mu\le\int\phi\,d\nu$ for every convex $\phi$ for which both expectations exist. Write $W_p$ for the usual Wasserstein distance and set
\[
 \cost_p^p(\mu,\nu)=\inf_{\pi}\int|y-x|^p\,\pi(dx,dy),
 \qquad \sigma_p(\nu)=\inf_{c\in\R}\left(\int |y-c|^p\,\nu(dy)\right)^{1/p},
\]
where the infimum defining $\cost_p^p$ is over couplings with $\E[Y\mid X]=X$. For $p>1$ the optimal constant $C_p$ is the supremum, over distinct laws in this order, of
\[
 \frac{\cost_p^p(\mu,\nu)}{W_p(\mu,\nu)\,\sigma_p(\nu)^{p-1}}.
\]
At $p=1$ the convention is $\sigma_1^0=1$. Put $\beta=p-1$ and
\[
 f(t)=(1-t)\big[t^\beta+(1-t)^\beta\big],\qquad A_p=\max_{0\le t\le1} f(t).
\]

\begin{theorem}\label{thm:main}
For $1<p<2$ the optimal constant is $C_p=1+A_p$. Equivalently,
\[
 C_p=1+\frac{x_p+x_p^p}{(1+x_p)^p},\qquad
 (p-1)x_p-1=p x_p^{p-1},\quad x_p>1 .
\]
The displayed root is unique. No pair of distinct marginal laws attains $C_p$. Combined with the known values $C_1=2$ and $C_p=2^{p-1}$ for $p\ge2$, this gives
\[
 C_p>2 \ (1<p<2),\qquad \lim_{p\downarrow1} C_p=3,\qquad
 \lim_{p\uparrow2} C_p=2 .
\]
\end{theorem}

For example, at $p=3/2$ we have $\sqrt{x_p}=(3+\sqrt{17})/2$ and $C_{3/2}=2.142985028\ldots$.
The two-point analysis in~\cite[Prop.~1(ii), Eq.~(21) and Rem.~1(i)]{JM} already identifies the one-variable maximum $A_p$, including its critical-point equation. Their inequalities read $2^{p-1}A_p\le C_p\le\min(2^{p-1}+2,2A_p)$. At $p=3/2$ these bounds are about $1.616425$ and $2.285970$. The new identity is $C_p=1+A_p$.

The key choice is to let one of the two endpoint probabilities tend to zero while keeping the inward displacement of the rare atom fixed. To see why more complicated laws do no worse, we first express the inverse-transform construction of~\cite{coupling,JM} as a mixture that preserves the ordinary optimal transport cost as well as both marginals.

\section{Reduction to pairs of two-point laws}
Take $a,b>0$ with $a+b\le1$. Consider the probability laws
\[
 \nu_{a,b}=\frac{b\delta_0+a\delta_1}{a+b},\qquad
 \mu_{a,b}=\frac{b\delta_a+a\delta_{1-b}}{a+b}.
\]
The increasing transport pairs $a$ with zero and $1-b$ with one. Since the terminal law has only two endpoints, a martingale starting at $x$ must choose one with probability $x$ and zero with probability $1-x$. These weights give the required terminal marginal, also when $a+b=1$.

\begin{lemma}\label{lem:block}
The supremum defining $C_p$ is unchanged when restricted to $(\mu_{a,b},\nu_{a,b})$.
\end{lemma}
\begin{proof}
Write $x(u),y(u)$ for the quantile functions of $\mu,\nu$ and $d=x-y$ on $(0,1)$. In convex order $\int_0^t d(u)\,du\ge0$ for every $t$, with equality at one. Couple the finite measures $d^+(u)\,du$ and $d^-(v)\,dv$ by their increasing quantiles, and call the resulting common-mass measure $\lambda(du,dv)$. Here $d^-$ is the positive magnitude of the negative part. The cumulative inequality orders the two quantiles, so $u\le v$ almost everywhere under $\lambda$. The two marginals are concentrated on disjoint sign sets, which excludes $u=v$. This is the ordered displacement pairing used in~\cite[Sec.~2, Eqs.~(8)--(13)]{JM}.

For each paired $(u,v)$ put $L=y(u)$, $R=y(v)$ and $D=R-L$. We have $L<x(u)\le x(v)<R$. Set $a=(x(u)-L)/D$ and $b=(R-x(v))/D$. Mix the affine images on $[L,R]$ of the two-point martingale laws above, with mixing measure
\[
 d\tau=\left(\frac1{aD}+\frac1{bD}\right)d\lambda .
\]
The block masses at its two starting locations, multiplied by $d\tau$, are $d\lambda/(aD)$ and $d\lambda/(bD)$. On taking marginals these recover Lebesgue measure on the sets $d>0$ and $d<0$. The same two masses occur at the two terminal locations. On $d=0$ add the mass $du$ of the stationary block at $x(u)=y(u)$. This produces a probability mixture with the desired marginals. The martingale property passes to the mixture: for every bounded measurable function $h$, each component gives zero integral to $h(x)(y-x)$, and hence so does the mixture. The blocks may share an atom; this argument still applies.

Denote the component laws by $\mu_B,\nu_B$, letting $\tau$ now include the stationary part. The same bookkeeping applied to the increasing transports gives the exact identity
\[
 \int W_p^p(\mu_B,\nu_B)\,d\tau(B)
   =\int_0^1 |d(u)|^p\,du=W_p^p(\mu,\nu).
\]
For every common center $c$ the blockwise infimum satisfies
$\int \sigma_p(\nu_B)^p\,d\tau(B)\le\int |y-c|^p\,\nu(dy)$. Thus the same bound holds with $\sigma_p(\nu)^p$ on the right. Translation and scaling preserve the ratio defining $C_p$. If $K$ bounds this ratio on the unit blocks, the mixed martingale has cost at most
\[
 K\int W_p(\mu_B,\nu_B)\sigma_p(\nu_B)^{p-1}\,d\tau(B)
 \ \le\ K W_p(\mu,\nu)\sigma_p(\nu)^{p-1}
\]
by H\"older's inequality. Conversely each unit block belongs to the original class.
\end{proof}

On a unit block the martingale cost, the transport cost, and the centered moment are
\begin{align*}
 \cost_p^p&=\frac{ab}{a+b}\big(f(a)+f(b)\big),\\
 W_p^p&=\frac{ab}{a+b}(a^\beta+b^\beta),\\
 \sigma_p^p&=\frac{ab}{a+b}\big(a^{1/\beta}+b^{1/\beta}\big)^{-\beta}.
\end{align*}
The last expression follows by minimizing $bc^p+a(1-c)^p$ on $[0,1]$ and dividing by $a+b$. Lemma~\ref{lem:block} therefore reduces the problem to the supremum of
\begin{equation}\label{eq:R}
 R_p(a,b)=\big(f(a)+f(b)\big)
 \left(\frac{(a^{1/\beta}+b^{1/\beta})^{\beta^2}}
 {a^\beta+b^\beta}\right)^{1/p}.
\end{equation}

\noindent At $p=3/2$, take $a=1/(1+x_{3/2})\simeq0.073075$ from Theorem~\ref{thm:main}. The symmetric choice $b=a$ gives the earlier lower bound. Decreasing $b$ makes the mass $b/(a+b)$ at the left endpoint smaller, while its inward displacement $a$ stays fixed. The values below are obtained by substitution in~\eqref{eq:R}, rounded to four decimals.
\begin{center}
\begin{tabular}{lccccc}
\hline
$b/a$ & $1$ & $10^{-2}$ & $10^{-4}$ & $10^{-6}$ & $\longrightarrow 0$ \\
$R_{3/2}(a,b)$ & 1.6164 & 2.0354 & 2.1315 & 2.1418 & $\longrightarrow 2.1430$ \\
\hline
\end{tabular}
\end{center}

\section{The scalar maximum}
By symmetry suppose $b\le a$, and set $t=(b/a)^\beta$. Write the last factor in~\eqref{eq:R} as $1/H$, where
\[
 H=\left(\frac{1+t}{(1+t^{1/\beta^2})^{\beta^2}}\right)^{1/p}
 \ \ge\ (1+t)^{1-\beta}
 \ \ge\ 1+\big(2^{1-\beta}-1\big)t .
\]
The first inequality uses $0\le t\le1$ and $(1-\beta^2)/p=1-\beta$. The second follows from the chord bound for this concave power. In particular $H>1$ on every nonstationary block. To compensate for the contribution of the second copy of $f$, we need the following elementary estimate.
\begin{lemma}\label{lem:scale}
If $0<a<1$ and $f(a)>1$, then $a^\beta<2(2^{1-\beta}-1)$.
\end{lemma}
\begin{proof}
For $a\ge1/2$ we have $f(a)\le2(1-a)\le1$, so $a<1/2$. When $\beta\le1/2$, this gives $a^\beta<2^{-\beta}\le2(2^{1-\beta}-1)$ because $2^\beta\le\sqrt{2}<3/2$.

Suppose $\beta\ge1/2$. Concavity gives $(1-a)^\beta\le1-\beta a$. The inequality $f(a)>1$ now gives $a^\beta>a/(1-a)+\beta a>(1+\beta)a$. Therefore
\[
 a^\beta<(1+\beta)^{-\beta/(1-\beta)}
 \le \frac{1-\beta}{1-\beta+\beta^2}
 \le \frac43(1-\beta)<2(2^{1-\beta}-1).
\]
The second inequality uses Bernoulli's inequality at exponent $\beta/(1-\beta)\ge1$. The final one follows from $e^z\ge1+z$ and $\log2>2/3$, the latter also following from strict convexity of $1/x$ on $[1,2]$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If either $f(a)$ or $f(b)$ is at most one, then $R_p(a,b)<1+A_p$ since $H>1$. Otherwise $f(b)\le1+b^\beta$. By Lemma~\ref{lem:scale} and $A_p\ge f(0)=1$,
\[
 f(a)+f(b)\le A_p+1+a^\beta t
 < (1+A_p)\big[1+(2^{1-\beta}-1)t\big]\le(1+A_p)H .
\]
This proves the strict upper bound on every nonstationary block. For distinct laws the mixing measure gives positive mass to such blocks. Integration in Lemma~\ref{lem:block} then preserves strictness.

Conversely fix $a\in(0,1)$ and let $b\downarrow0$. Formula~\eqref{eq:R} tends to $1+f(a)$, proving sharpness. Since $(f(t)-1)/t^\beta\to1$ as $t\downarrow0$, the maximum of $f$ exceeds one. It is attained in $(0,1/2)$. Substituting $x=(1-t)/t$ gives $f(t)=(x+x^p)/(1+x)^p$. Its derivative with respect to $x$ has the sign of $1+p x^{p-1}-(p-1)x$. This expression is positive at one and increases to a maximum before decreasing to minus infinity, which proves the root formula and uniqueness. Finally $A_p\le2$ and for fixed $0<t<1/2$, $f(t)\to2(1-t)$ as $p\downarrow1$. Letting $t\downarrow0$ gives $A_p\to2$. As $p\uparrow2$, $f(t)\to1-t$ uniformly on $[0,1]$ by joint continuity near $\beta=1$.
\end{proof}

\section{A uniform quantile endpoint}
For $1<p<2$ the moment $\int |y-c|^{p-1}\,\nu(dy)$ is finite and has a direct meaning even though $p-1<1$. This yields an endpoint outside the one-dimensional minimum-cost range in Theorem~1(i) of Jourdain and Shao~\cite{JS}.
\begin{corollary}
Suppose $\mu,\nu$ satisfy the hypotheses of Theorem~\ref{thm:main}, and their uniform quantile distance $W_\infty(\mu,\nu)=\operatorname*{ess\,sup}_{0<u<1}|x(u)-y(u)|$ is finite. Then
\[
 \cost_p^p(\mu,\nu)\le 2A_p W_\infty(\mu,\nu)
 \inf_{c\in\R}\int |y-c|^{p-1}\,\nu(dy).
\]
The constant $2A_p$ is sharp and is attained by a symmetric two-point pair.
\end{corollary}
\begin{proof}
On a unit block the infimum of the terminal moment of order $\beta<1$ equals $\min(a,b)/(a+b)$. Its minimum lies at zero or one by concavity between the endpoints. The increasing transport has uniform displacement $\max(a,b)$, so the block ratio is precisely $f(a)+f(b)\le2A_p$. In the mixture of Lemma~\ref{lem:block} every local uniform displacement is at most the essential supremum of $|d|$, apart from a $\tau$-null set. The terminal moments again integrate against any common center. This proves the inequality. Taking $a=b$ at a maximizer of $f$ gives equality.
\end{proof}

\paragraph{Verification and materials.}
The \href{https://doi.org/10.5281/zenodo.24710700}{archived source and verification files} contain the Lean proof of the two-variable supremum in~\eqref{eq:R}, including the strict upper bound and the one-sided sharpness limit. Lemma~\ref{lem:block} supplies the measure-theoretic passage to general marginals in the mathematical proof. An independent finite-law check compares the constructed coupling with a linear program for the least martingale cost.

\paragraph{Author contributions and use of AI.}
Peiwei Wu and Qian Peng chose to investigate a public problem connected to quantitative finance and asked for a comparison with prior results. OpenAI Codex identified the sharp-constant gap, developed the reduction and scalar estimates, searched the literature, implemented the Lean and numerical checks, and drafted and revised the text.

\end{document}